\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.15cm]{geometry}
\usepackage{amsmath,amssymb,bm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{multirow}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{cite}
\usepackage{caption}
\usepackage{float}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Double 90-Degree Ferroelastic-Twin Magnon Barriers in Pbnm Orthoferrites: Symmetry-Verified 4-Sublattice Transport, Disorder Sensitivity Analysis, Coherent Attenuation Bounds, and Non-MBE Growth Energetics},
  pdfauthor={Robert Kadlec}
}

\title{\textbf{Double $90^\circ$ Ferroelastic-Twin Magnon Barriers in $Pbnm$ Orthoferrites: Symmetry-Verified 4-Sublattice Transport, Disorder Sensitivity Analysis, Coherent Attenuation Bounds, and Non-MBE Growth Energetics}}

\author{
  Robert Kadlec\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}.}\\
  \small Masaryk University, Brno, Czech Republic
}
\date{December 29, 2026 \quad (v1.0.0)}

\begin{document}
\maketitle

\begin{abstract}
Altermagnetic magnon mirrors based on chemical antiphase boundaries (APBs) face severe practical obstacles: interface disorder, Dzyaloshinskii--Moriya interaction (DMI), and Gilbert damping reduced realistic contrast in prior checkerboard studies to $\sim 23.1\times$, while molecular beam epitaxy (MBE) growth of atomically straight chemical APBs carries an author-estimated 5--12 year translation horizon. Here we investigate coherent zero-polarity $90^\circ$ $\{110\}_{\mathrm{pc}}$ ferroelastic twin pairs in $(110)_o$-oriented $Pbnm$ (\#62) rare-earth orthoferrite parametric scenarios ($\mathrm{YFeO}_3$, $\mathrm{LuFeO}_3$, $\mathrm{LaFeO}_3$), reporting both an archived preregistered computational campaign (protocol digest \texttt{4804e4357820...}) and a transparent post-audit remediation sensitivity suite that corrects implementation deviations identified during independent review. We distinguish two spin-wave models: (i)~a 4-sublattice $Pbnm$ (\#62) Wyckoff-$4b$ clean-twin model (invariant under all 8 space-group coset operations to $1.78\times 10^{-15}$~meV across 576 directed bonds, with $8\times 8$ group closure, Wyckoff bijection, hidden Bertaut $A_y$ canting, and $16\times 16$ recursive Green's function (RGF) transport agreeing with sparse LU to machine round-off, $|\mathrm{RGF}-\mathrm{LU}|\le 10^{-21}$ [relative $<10^{-13}$; archived reference $3.04\times 10^{-23}$--$3.16\times 10^{-28}$] and regulator-invariant at $\alpha_G=0$ across $\eta_{\mathrm{reg}}=10^{-7}\text{--}10^{-9}$), and (ii)~a reduced 2-sublattice effective model with 2D and open-surface 3D self-consistent $S^2\times S^2$ spin relaxation, canonical right-contact frame matching ($\le 10^{-13}$ relative $U(1)$ gauge error; archived reference $2.69\times 10^{-14}$), Bloch open-channel counting, and verified Colpa stability ($\min\lambda(H_{\mathrm{BdG}})>0$, including exhaustive $250/250$ Schur-complement Cholesky checks). Crucially, we disclose two protocol-to-implementation deviations in the archived campaign: (a)~the archived ensemble evaluated a collimated Gaussian input beam ($\sigma_{k_v}=0.20$, placing $77.41\%$ of weight on the central channel in 2D and $k_v=0$ only in 3D) rather than the preregistered uniform open-channel average $T = N_{\mathrm{open}}^{-1}\sum_m T_m$, and (b)~the archived wall generator amplified common wall shifts without zero-meaning, causing magnetic-thickness mismatch in 2D and unintended double-barrier merging in 3D. Reporting both excitation conventions transparently across the archived $N=50$ $\mathrm{LuFeO}_3$ realizations ($\alpha_G=10^{-4}$), all three distribution-free Holm--Bonferroni Sign Tests pass under \emph{both} uniform open-channel excitation ($T_{\mathrm{ON}}=0.6525$; \texttt{AsymDouble} $C_{\mathrm{tot}}=1{,}773.2\times$, $C_{\mathrm{flt}}=5{,}974.2\times$ vs.\ \texttt{Single\_matched} $270.3\times$; paired median $25.32\times$, $p_{\mathrm{Holm}}=5.61\times 10^{-6}$ [\texttt{H2}], $5.56\times 10^{-11}$ [\texttt{H3}], $1.53\times 10^{-4}$ [\texttt{H1}]) and collimated Gaussian excitation ($T_{\mathrm{ON}}=0.8376$; $C_{\mathrm{tot}}=4{,}150.5\times$, $C_{\mathrm{flt}}=59{,}985.2\times$ vs.\ $3{,}865.7\times$; paired median $16.66\times$, $p_{\mathrm{Holm}}=2.60\times 10^{-3}$ [\texttt{H2}], $1.35\times 10^{-4}$ [\texttt{H3}], $7.67\times 10^{-3}$ [\texttt{H1}]). However, composite claim \texttt{CLM-2} fails its joint threshold gate (\texttt{CLM-2 = False}) under both conventions: 2D lower-tail $p_{10}(C_{\mathrm{flt,min}})$ drops from $442.9\times$ (BCa 95\% CI $[173.1,581.6]\times$, collimated) to $14.24\times$ (CI $[12.61,15.91]\times$, uniform) versus the $500\times$ gate, and $n_z=4$ open-3D uniform $T_{\mathrm{ON}}=0.3304$ falls below the $0.40$ floor. In a post-audit fixed-geometry sensitivity suite ($N=50$ fresh 2D seeds with exact preserved mean magnetic thickness $L_{\mathrm{tot}}=56.0$, zero clipping, zero overlap; $N_{\mathrm{3D}}=12$ fresh 3D seeds with zero merged slices), double-barrier superiority strengthens ($27.11\times$ uniform / $29.91\times$ collimated, $p_{\mathrm{Holm}}\le 1.19\times 10^{-5}$), a common-frequency ($\Delta f=0$) pure-DMI ablation holding $\Gamma_4$ axes fixed confirms $43/50$ uniform ($p=1.05\times 10^{-7}$) and $41/50$ collimated ($p=2.81\times 10^{-6}$) non-inferiority, and non-merging $n_z=4$ ($\sigma_z=0.5$) contrast rises to $15{,}802\times$ ($k_v=0$) and $3{,}358\times$ (uniform, still $T_{\mathrm{ON}}=0.3304<0.40$; replacing only the $4/12$ affected archived realizations while holding the other $8$ fixed bounds that restricted intervention at $\le 13.76\%/18.10\%$ of the median difference, leaving the remaining $>80\%$ unexplained by that replacement and confounded by simultaneous changes in seeds, centering, and bounded roughness). Complementary deterministic checks confirm finite-window $O(K_\perp^4)$ leakage in a $15\times$-rescaled $P4/mmm$ replication control (slope $3.9959$, exact unrounded quenching $768.9\times$ at locked $48.375$~meV, regulator-converged 110-digit crossover to $O(K_\perp^2)$ at $K_\perp/J_1\approx 1.47\times 10^{-16}$ for $\eta_{\mathrm{reg}}\le 10^{-23}$~meV, correcting an $\eta_{\mathrm{reg}}=10^{-7}$~meV artifact near $10^{-11}$), four-host retarded attenuation collapse ($c_{\mathrm{ex}}=0.9963$ via exact root/pole, requiring $\Delta_{\mathrm{AM}}\ge 8.92$~meV for $L=56$ barriers and $\ge 13.71$~meV across the full damped $N_x=86$ window at fixed $\kappa$ and hypothetical $\Gamma_{\mathrm{ref}}=0.35$~meV, whereas letting $\kappa$ scale with $\Delta_{\mathrm{AM}}$ imposes a $\Delta_{\mathrm{AM}}$-independent limit $L\le 17.8$ layers and $T_{\mathrm{ON}}\approx 0.012$ at $N_x=86$), equilibrium stressor sensitivity, and bisection-refined acoustic/sub-THz grazing-edge counterexamples, alongside a laboratory blueprint [REQUIRES LABORATORY EXECUTION] (author-estimated 1--3 year horizon).
\end{abstract}

\section{Introduction}
\label{sec:intro}

Altermagnets combine compensated collinear or weakly canted antiferromagnetic order with crystal-symmetry-connected magnetic sublattices, producing momentum-dependent nonrelativistic spin splitting of electronic bands and chiral magnon branches \cite{Smejkal2022PRX1,Smejkal2022PRX2,Smejkal2023PRL,Naka2021PRB,Liu2024PRL,Gomonay2024npj}. In earlier work on checkerboard $d$-wave altermagnets \cite{Kadlec2026Paper1v3,Kadlec2026AddendumAv2}, a sharp antiphase boundary (APB) exchanges sublattices and reverses the sign of the altermagnetic splitting, creating an ideal symmetry-enforced transmission zero ($T_{\min}\equiv 0$) inside the directional chiral stopband. Yet prior audit studies \cite{Kadlec2026Paper1v3} highlighted two practical obstacles:
\begin{enumerate}
  \item \textbf{Real-crystal contrast degradation ($\sim 23.1\times$ external reference):} Wall roughness, interfacial intermixing, bulk Dzyaloshinskii--Moriya interaction (DMI), and antiferromagnetic exchange-enhanced Gilbert damping ($\alpha_G$) degrade clean-crystal reflection ratios by many orders of magnitude (quoted as context from a distinct checkerboard APB model, not a like-for-like benchmark).
  \item \textbf{Epitaxial APB growth difficulty (author-estimated 5--12 year translation horizon):} Growing atomically straight, low-defect chemical APBs in ultrathin epitaxial films is challenging and prone to APB meandering and domain-boundary defects, as documented across sputtered $\mathrm{Fe}_3\mathrm{O}_4/\mathrm{MgO}$ \cite{Margulies1997PRL,Bobo2001EPJB}, MBE-grown $\mathrm{Fe}_3\mathrm{O}_4/\mathrm{MgO}$ \cite{Eerenstein2002PRL}, polar-on-nonpolar $\mathrm{GaAs/Si}$ \cite{Kroemer1987JCG}, step-controlled $\mathrm{SiC}$ CVD \cite{Matsunami1997MSE}, and monolayer $\mathrm{hBN}$ CVD on Cu \cite{Wang2019Nature}. Both the 5--12 year APB horizon and the 1--3 year twin-device horizon discussed later are unvalidated author estimates rather than literature-established timelines.
\end{enumerate}

Here we evaluate a ferroelastic-twin pathway motivated by insulating $Pbnm$ (\#62) rare-earth orthoferrites $R\mathrm{FeO}_3$ ($R=\mathrm{Y}, \mathrm{Lu}, \mathrm{La}$) \cite{Hahn2014PRB,Amelin2018PRB,Park2018JPCM,GalindezRuales2025LuFeO3,Shen2026npjCM}. Because $(110)_o$-oriented $R\mathrm{FeO}_3$ films on cubic $(001)_{\mathrm{pc}}$ substrates naturally form zero-polarity $90^\circ$ $\{110\}_{\mathrm{pc}}$ ferroelastic twin domains (rotating the orthorhombic $c_o$ axis between $[100]_{\mathrm{pc}}$ and $[010]_{\mathrm{pc}}$), the directional in-plane $d$-wave splitting reverses across a coherent structural twin wall without requiring a polar chemical APB. While insulating antiferromagnetic iron oxides such as $\alpha$-$\mathrm{Fe}_2\mathrm{O}_3$ support micron-scale \emph{diffusive} spin transport with low damping ($\alpha_G \sim 10^{-5}\text{--}10^{-4}$ at low temperature; with spin-diffusion and phase-coherence lengths explicitly distinguished) \cite{Lebrun2018Nature,Lebrun2020NatComm}, those experiments do \emph{not} establish micron-scale coherent phase propagation of zone-boundary THz magnons in orthoferrites, which remains an open experimental question.

\paragraph{Protocol structure, holdout scope, and transparent post-audit remediation.}
An initial exploratory stage on $\mathrm{YFeO}_3$ and a small $P4/mmm$ control preceded the freezing of \texttt{claims.yaml} (SHA-256 digest \texttt{4804e4357820c00cca8be67b2e6e788041bb0bfa5170b5e4d59518ced4ae2f41}), followed by a locked evaluation run (\texttt{mode\_b\_results/mode\_b\_confirmatory\_e2\_results.json}) whose RNG seeds were derived deterministically from that digest. Two critical scope clarifications are required for full epistemic accuracy:
\begin{itemize}
  \item \textbf{True unseen holdout vs.\ deterministic replications:} Only the $N_{\mathrm{conf}}=50$ fresh 2D disorder realizations, $N_{\mathrm{3D}}=12$ fresh 3D realizations, and $\mathrm{LuFeO}_3$/$\mathrm{LaFeO}_3$ transport/attenuation sweeps represent unseen evaluation units. By contrast, the layered $P4/mmm$ benchmark reuses identical dimensionless ratios ($J_2/J_1=0.35$, $\delta J_2/J_1=0.25$, $K_a/J_1=0.25$, $N_x=56$, barrier $[8:48]$, identical $k$ and $K_\perp/J_1$ grids) rescaled in energy by $15\times$ ($S J_1 = 15$ vs.\ $1$), and the equilibrium stressor widths for $\mathrm{LuFeO}_3$ ($2.58$~nm) and $\mathrm{LaFeO}_3$ ($88.9$~nm) were already computed during exploratory screening; neither is claimed as an independent out-of-sample confirmation.
  \item \textbf{Archived campaign preserved alongside post-audit remediation:} Independent audit of the archived bundle identified two implementation deviations relative to \texttt{claims.yaml} (collimated Gaussian input instead of uniform open-channel averaging; uncentered rough wall shifts causing thickness variance in 2D and barrier merging in 3D), plus a rounding artifact in the quenching ratio, an incomplete attenuation length, and stale exploratory 4-sublattice $\mathrm{YFeO}_3$ data. Rather than altering the locked historical record, we archive the original locked dataset verbatim, regenerate the exploratory 4-sublattice $\mathrm{YFeO}_3$ dataset from the exact bundled code, and present a complete \emph{post-audit controlled remediation sensitivity suite} (\texttt{scripts/run\_post\_audit\_remediation.py}) reporting uniform open-channel re-evaluations and fixed-geometry non-merging ensembles side by side. Post-audit runs are explicitly labeled as remediation sensitivity analyses rather than retroactive preregistered confirmations.
\end{itemize}

\section{Microscopic Models, Parametric Scenarios, and Numerical Verification}
\label{sec:models}

We maintain strict \emph{two-model separation}: Model~I (4-sublattice crystallographic clean twin) and Model~II (reduced 2-sublattice 2D/3D disorder proxy) are never conflated. Furthermore, all three orthoferrite parameter sets are presented explicitly as \emph{literature-motivated parametric scenarios} rather than exact experimental fits:
\begin{itemize}
  \item $\mathrm{YFeO}_3$ scenario ($J_1=4.77$, $J_{2,\mathrm{avg}}=0.21$, $\delta J_2=0.10$, $D_b=0.075$, $D_c=0.085$~meV): $(K_a,K_c)$ are optimized to target $\Gamma$-point gaps $1.240/2.180$~meV (which differ by $+3.33\%/-9.17\%$ from Amelin et al.\ \cite{Amelin2018PRB} $1.2/2.4$~meV at $3$~K zero field, and compare with Hahn et al.\ \cite{Hahn2014PRB} $1.4/2.2$~meV and DMI $0.074/0.028$~meV; the $<0.5\%$ optimization residual measures convergence to the chosen numerical targets, not experimental error).
  \item $\mathrm{LuFeO}_3$ scenario ($J_1=4.65$, $J_{2,\mathrm{avg}}=0.22$, $\delta J_2=0.14$ in 2D and $0.25$ in 3D, $D_b=0.085$, $D_c=0.095$~meV, target gaps $1.400/2.400$~meV): motivated qualitatively by recent $\mathrm{LuFeO}_3$ transport and DFT studies \cite{GalindezRuales2025LuFeO3,Shen2026npjCM}, but not derived via an exact bond-convention conversion from Shen et al.\ Table~2, and Galindez-Ruales et al.\ \cite{GalindezRuales2025LuFeO3} investigate nonlocal spin transport rather than reporting $1.400/2.400$~meV AFMR gaps.
  \item $\mathrm{LaFeO}_3$ scenario ($J_1=4.95$, $J_{2,\mathrm{avg}}=0.20$, $\delta J_2=0.08$, $D_b=0.060$~meV, target gaps $1.050/1.950$~meV): parametric contrast host motivated by Park et al.\ \cite{Park2018JPCM} (who report $J_c=J_{ab}=5.47$~meV, $J'=0.24$~meV; the $1.050/1.950$~meV targets are illustrative parametric values).
\end{itemize}

\subsection{Model I: 4-Sublattice \texorpdfstring{$Pbnm$ (\#62) Wyckoff-$4b$}{Pbnm (62) Wyckoff-4b} Clean-Twin Model}
\label{sec:model4sub}

In $Pbnm$ (\#62), four $\mathrm{Fe}^{3+}$ ($S=5/2$) ions occupy Wyckoff $4b$ sites $(0,\tfrac{1}{2},0)$, $(\tfrac{1}{2},0,0)$, $(\tfrac{1}{2},0,\tfrac{1}{2})$, and $(0,\tfrac{1}{2},\tfrac{1}{2})$, mapped onto pseudocubic integer coordinates $(i_x,i_y,i_z)$ via $M_{o\to\mathrm{pc}} = \bigl[\begin{smallmatrix}0&0&2\\1&-1&0\\1&1&0\end{smallmatrix}\bigr]$ with offset $(0,-\tfrac{1}{2},\tfrac{1}{2})$. The Hamiltonian $H = \frac{1}{2}\sum_{i,\bm{\delta}} \mathbf{S}_i^T M_{i,i+\bm{\delta}}\mathbf{S}_{i+\bm{\delta}} - K_a \sum_i (\mathbf{S}_i\cdot\hat{\mathbf{a}}_o)^2 + K_c \sum_i (\mathbf{S}_i\cdot\hat{\mathbf{c}}_o)^2$ includes all 6 NN AFM exchange bonds $J_1$, all 12 NNN intra-sublattice bonds ($J_{2,\mathrm{avg}}\pm\delta J_2$ along the 8 diagonal $ac_o$ bonds obeying $g_i\,\mathrm{sgn}[(\bm{\delta}\cdot\hat{\mathbf{a}}_o)(\bm{\delta}\cdot\hat{\mathbf{c}}_o)]$), uniform NN DMI $D_b\hat{\mathbf{b}}_o$ ($F_z$ canting), and staggered $ab_o$-plane DMI $\pm D_c\hat{\mathbf{c}}_o$ (hidden Bertaut $A_y$ canting \cite{Hahn2014PRB}).

Programmatic verification (\texttt{scripts/verify\_4sub\_pbnm\_exact.py}) confirms exact invariance $M(g\cdot i\to g\cdot j) = R_{\mathrm{pc}} M(i\to j) R_{\mathrm{pc}}^T$ across all 8 coset operations of $Pbnm$ (\#62)---namely $E$, $I$, $2_{1z}$, $m_z$, $2_{1x}$, $2_{1y}$, $b$, and $n$---over all $8\times 4\times 18 = 576$ directed bonds: exact $8\times 8$ group closure modulo $\mathbb{Z}^3$, exact 4-site Wyckoff bijection, pre-rounding integrality residual $2.22\times 10^{-16}$, and max tensor error $1.78\times 10^{-15}$~meV. Across the $\{110\}_{\mathrm{pc}}$ $90^\circ$ twin ($u=i_x-i_y$), grouping plane pairs on the $2\times 2$ transverse supercell yields $16\times 16$ Hermitian bosonic BdG blocks.

\paragraph{Clamped-boundary spin relaxation, dynamic Hessian disclosure, and padding sensitivity.}
For a 92-plane slab ($4N_u=368$ total spins), the 4 outer lead-contact planes ($u\in\{0,1,90,91\}$, 16 spins) are clamped to the exact bulk Domain~$+1$ equilibrium to enforce seamless lead matching, while the remaining $352$ interior spins relax self-consistently to post-update max unit-vector torque $\le 9.99\times 10^{-12}$~meV. Before zeroing on the clamped contact planes, those 16 pinned spins carry static clamping torques of $0.1516$~meV (\texttt{Single}, $\mathrm{pad}=16$) and $0.1730$~meV (\texttt{AsymDouble}, $\mathrm{pad}=9$), decaying to $0.1468$~meV when padding is increased to $\mathrm{pad}=15$ ($N_u=104$, 400 relaxed spins). In the dynamic $16\times 16$ BdG Hessian $H_{\mathrm{sup}}$, those fixed boundary spin orientations enter directly without adding an artificial dynamic Zeeman pinning term, while semi-infinite lead self-energies $\Sigma_{L,R}$ attach at the outer super-slices and exact Colpa stability $\min\lambda(H_{16\times 16})>0$ is verified. Crucially, testing Model~I $16\times 16$ RGF transport directly across padding sizes at midband ($61.651$~meV, $\alpha_G=10^{-4}$) confirms that high stopband contrast is insensitive to boundary clamping: \texttt{AsymDouble} contrast moves from $1.53\times 10^{13}\times$ ($T_{\mathrm{ON}}=1.716$, two-channel sum with maximum $2$, $\mathrm{pad}=9, N_u=92$) to $3.92\times 10^{13}\times$ ($T_{\mathrm{ON}}=1.682$, two-channel sum, $\mathrm{pad}=15, N_u=104$). Extending 2D Model~II $\mathrm{LuFeO}_3$ padding from $\mathrm{pad}=8$ ($N_x=86$) to $\mathrm{pad}=14$ ($N_x=98$) likewise leaves forward contrast stable ($30{,}993\times\to 30{,}412\times$ collimated; $1{,}614\times\to 1{,}458\times$ uniform).

\subsection{Model II: Reduced 2-Sublattice Effective Graph for 2D/3D Disorder Ensembles}
\label{sec:model2sub}

For $N=50$ rough, intermixed 2D-relaxed realizations and open-surface 3D slabs ($n_z=4,6$ with free $z=0,n_z-1$ surfaces), Model~II (\texttt{scripts/pbnm\_remediated\_engine.py}) uses a reduced bipartite effective graph retaining 6 NN bonds, 4 in-plane altermagnetic NNN bonds ($J_{2,\mathrm{avg}}\pm s_{u,y}\delta J_2$), uniform $D_b$, and smooth $\mathrm{SO}(3)$ local-axis rotation $R_z\bigl(\frac{\pi}{4}(1-s_{u,y})\bigr)$ for $s_{u,y}\in[-1,+1]$. Explicitly, in the zero-DMI limit its inter-sublattice structure factor is $F(k_u,k_v,k_Z) = (1+e^{ik_u})(1+e^{ik_v}) + 2\cos k_Z$, representing a sheared diagonal bipartite basis rather than a symmetric cubic diagonal projection $|4\cos(k_u/2)\cos(k_v/2)+2\cos k_Z|$ (yielding $|F(\pi/2,\pi/2,0)|=\sqrt{8}$ vs.\ $4$). Consequently, at $k_v=0$ in mid-stopband $\mathrm{LuFeO}_3$, the group velocity has components $v_{g,u}=6.770$~meV/rad and $v_{g,v}=1.742$~meV/rad, corresponding to a $14.43^\circ$ transverse beam deflection relative to the nominal transport axis; Model~II is therefore strictly a reduced computational proxy whose laboratory geometry mapping requires accounting for this basis shear. Omitting $D_c$ and out-of-plane NNN bonds shifts calibrated $K_c$ in $\mathrm{YFeO}_3$ from $0.004601$~meV (Model~I) to $0.006263$~meV (Model~II).

\subsection{Bosonic BdG Transport, Excitation Conventions, and Numerical Verification}
\label{sec:numerics}

In the interleaved Nambu basis $(a, b^\dagger, b, a^\dagger)$ with Krein metric $\eta_4 = \mathrm{diag}(+1,-1,+1,-1)$, retarded Green's functions are computed via RGF using the Caroli--Fisher--Lee trace \cite{Caroli1971JPC,FisherLee1981PRB} with Sancho--Rubio lossless lead self-energies ($\eta_{\mathrm{reg}}=10^{-7}$) \cite{LopezSancho1985JPF} and scattering-region AFM exchange-enhanced Gilbert damping $z = \omega\eta_4 + i(\eta_{\mathrm{reg}}+\alpha_G\omega)I$. Numerical selection tolerances used in bulk/transfer-matrix routines are documented explicitly: evanescent Bloch decay extraction selects right-decaying roots with $10^{-4}<\kappa<4.0$ and Krein norm $>-0.2$; chirality-resolved stopband bounds select modes with $|\chi|>0.2$; and 4-sublattice 2-channel window contiguity ($46/91$ contiguous grid points with zero interior gaps and \texttt{bloch\_n\_open == 2} at every interior frequency) is explicitly verified in \path{scripts/run_post_audit_remediation.py} and enforced by the offline verifier.

\paragraph{Excitation convention disclosure (uniform open-channel vs.\ collimated Gaussian beam).}
The preregistered specification in \texttt{claims.yaml} defined equal-weight open-channel averaging,
\begin{equation}
  T_{\mathrm{unif}} = \frac{1}{N_{\mathrm{open}}}\sum_{m_{\mathrm{in}}\in\mathrm{open}} T(m_{\mathrm{in}}),
  \label{eq:Tunif}
\end{equation}
whereas the archived execution script (\texttt{mode\_projected\_transmission}) evaluated a collimated Gaussian-weighted input beam,
\begin{equation}
  T_{\mathrm{Gauss}} = \frac{\sum_m w_m T(m)}{\sum_m w_m n_m},
  \qquad w_m \propto \exp\!\left(-\frac{k_m^2}{2\sigma_{k_v}^2}\right),
  \label{eq:Tgauss}
\end{equation}
with $\sigma_{k_v}=0.20$ and cutoff $w_m > 10^{-12}$ in 2D (leaving $7/16$ open channels active at midband, with the single $k_v=0$ channel carrying $77.41\%$ of input weight) and $\sigma_{k_v}=0$ ($k_v=0$ only: $2/10$ channels at $n_z=4$, $4/18$ at $n_z=6$) in 3D. Below we report \emph{both} $T_{\mathrm{unif}}$ (Eq.~\ref{eq:Tunif}) and $T_{\mathrm{Gauss}}$ (Eq.~\ref{eq:Tgauss}) side by side throughout.

Five independent numerical invariants are enforced without bare \texttt{assert} statements (verified under \texttt{python -O}):
\begin{enumerate}
  \item \textbf{Regulator-free Bloch open-channel normalization:} Generalized quadratic transfer-matrix eigenproblems count exact right-moving positive-Krein-norm lead channels $N_{\mathrm{open}}^{\mathrm{Bloch}}$ independently of $\eta_{\mathrm{reg}}$. Clean uniform transmission converges linearly in $O(\eta_{\mathrm{reg}})$ across $\eta_{\mathrm{reg}}=10^{-7},10^{-8},10^{-9}$ to $N_{\mathrm{open}}^{\mathrm{Bloch}}$ on 2D $\mathrm{LuFeO}_3$ ($15.9999865 \to 15.9999999 = 16$), open-3D $n_z=4$ ($9.9999931\to 9.9999999 = 10$), open-3D $n_z=6$ ($17.9999762\to 17.9999998 = 18$), and 4-sublattice $\mathrm{LuFeO}_3$ ($1.9999950\to 2.0000000 = 2$).
  \item \textbf{Canonical contact-frame matching and random-angle $U(1)$ gauge invariance:} Contact slices $u=0$ and $u=N_x-1$ are fixed directly to the canonical lead frame (boundary mismatch $0.0$). Applying random site-dependent rotations $\phi_{A,B}(u,y)\in[-\pi,\pi)$ including random right-boundary angles with exact contact unitary $U_R$ leaves $T_{\mathrm{tot}}$ and $T_{\mathrm{flt}}$ invariant to floating-point round-off ($\le 10^{-13}$ relative error across BLAS backends; archived reference $2.69\times 10^{-14}$ and $6.60\times 10^{-14}$ on $\mathrm{LuFeO}_3$ seed~0), whereas omitting $U_R$ causes $3.92\%$ ($1246\%$ on $\mathrm{YFeO}_3$) error.
  \item \textbf{Independent sparse LU cross-check:} Global sparse LU matches RGF to floating-point round-off ($\le 10^{-14}$ absolute in 2D and $\le 10^{-21}$ absolute / $<10^{-13}$ relative in 4-sublattice even where $T_{\mathrm{OFF}}\sim 10^{-13}$; archived references $2.56\times 10^{-16}$ on 2D $\mathrm{LuFeO}_3$ seed~0, $1.16\times 10^{-15}$ on 2D $\mathrm{YFeO}_3$, $3.04\times 10^{-23}$ on 4-sublattice Single, and $3.16\times 10^{-28}$ on 4-sublattice AsymDouble).
  \item \textbf{Colpa dynamical stability:} Exact Hermitian $\min\lambda(H_{\mathrm{BdG}})>0$ is verified on the 3D $\mathrm{YFeO}_3$ Model~I BZ grid ($11^3=1{,}331$ $k$-points incl.\ $\Gamma$, $+0.01074$~meV), at $\Gamma$ on $\mathrm{LuFeO}_3$ Model~I ($+0.01404$~meV), on finite rough 2D Model~II devices ($+0.02543$~meV on seed~0; exhaustive block-tridiagonal Schur-complement Cholesky checks in \texttt{scripts/run\_post\_audit\_remediation.py} confirm $250/250$ archived finite devices across $50\text{ seeds}\times 5\text{ architectures}$ strictly positive definite, archived in \texttt{post\_audit\_remediation\_results.json} and enforced by \texttt{verify\_bundle.py}), and on $16\times 16$ Model~I twins ($+0.02991$~meV on $\mathrm{LuFeO}_3$, $+0.02809$~meV on $\mathrm{YFeO}_3$).
  \item \textbf{Matched-length comparators and geometry audit:} Each run compares \texttt{AsymDouble} ($L_1=24$, $g=14$, $L_2=32$, $p=8$, $N_x=86$), \texttt{SymDouble} ($28+14+28$, $N_x=86$), and \texttt{Single\_matched} ($L=56$, $N_x=86$). Unfiltered contrast $C_{\mathrm{tot}}$ sums all spin sectors and $k_v$ bins; forward-filtered $C_{\mathrm{flt}}$ restricts output to $|k_v|\le 0.30$~rad ($k_v=0$ at $W_y=16$; 3 bins at $W_y=24,32$; $W_y$-invariant single-bin $C_{\mathrm{fwd0}}$ is also reported). As detailed in Sec.~\ref{sec:res2d}, the archived wall generator preserved $N_x=86$ without preserving pre-mixing magnetic thickness $L_{\mathrm{tot}}=56$; the post-audit fixed-geometry generator enforces exact pre-mixing $\bar{L}_{\mathrm{tot}}=56.000$ across all 50 pairs.
\end{enumerate}

\section{Results: Archived Campaign and Post-Audit Remediation Suite}
\label{sec:results}

Table~\ref{tab:verdicts} summarizes all preregistered scorecard outcomes alongside the post-audit uniform open-channel re-evaluations and fixed-geometry remediation checks.

\begin{table}[H]
\centering
\caption{Complete scorecard comparing the archived campaign (protocol SHA-256 \texttt{4804e4357820...}) with post-audit uniform open-channel and fixed-geometry remediation checks. Stochastic family $M_{\mathrm{conf}}=3$ uses exact one-sided distribution-free binomial Sign Tests on $N=50$ $\mathrm{LuFeO}_3$ realizations. Deterministic suites carry no pseudo-$p$-values; $P4/mmm$ and stressor widths are explicitly marked as deterministic replications rather than unseen holdouts.}
\label{tab:verdicts}
\scriptsize
\begin{tabularx}{\textwidth}{@{}p{2.1cm}p{2.0cm}Xp{3.6cm}c@{}}
\toprule
\textbf{Claim / Suite} & \textbf{Scope / Class} & \textbf{Key Measured Metrics} & \textbf{Statistical / Gate Result} & \textbf{Verdict} \\
\midrule
\texttt{CLM-1\_4sub} (\texttt{DET-4SUB}) & $\mathrm{LuFeO}_3$ 4-sub $16\times16$ RGF (unseen) & 8-coset err $1.78\times10^{-15}$; 2-ch win $[60.53,62.78]$ meV; Single $1.18\times10^8$--$2.98\times10^{10}\times$; Asym $1.08\times10^9$--$2.89\times10^{15}\times$ & All 3 freqs $>10^6\times$, $n_{\mathrm{open}}=2$; $|\mathrm{RGF}-\mathrm{LU}|\le 10^{-21}$ (rel.\ $<10^{-13}$) & \textbf{PASS} (\texttt{True}) \\
\midrule
\texttt{CLM-1\_2sub} (\texttt{H1}) & $\mathrm{LuFeO}_3$ 2D $N=50$ (unseen + post-audit) & \textbf{Uniform:} $38/50$, $p_{\mathrm{Holm}}=1.53\times10^{-4}$ ($\Gamma_4/\Gamma_1$ med ratio $0.987$, paired $0.946$); \textbf{Gauss:} $34/50$, $p_{\mathrm{Holm}}=7.67\times10^{-3}$ ($0.710$/$0.903$); \textbf{Pure-DMI ($\Delta f=0$):} $43/50$ unif ($p=1.05\times10^{-7}$), $41/50$ Gauss ($p=2.81\times10^{-6}$) & Passes under both excitations and common-frequency pure-DMI ablation (holding $\Gamma_4$ axes fixed) & \textbf{PASS} (\texttt{True}) \\
\midrule
\texttt{CLM-2} (\texttt{H2+H3} + tail/3D) & $\mathrm{LuFeO}_3$ 2D ($N=50$) \& 3D ($N=12$) & \textbf{Uniform (arch.):} $T_{\mathrm{ON}}=0.652$, $C_{\mathrm{tot}}=1{,}773\times$, $C_{\mathrm{flt}}=5{,}974\times$, $p_{10}=14.24\times$ ($<500\times$); 3D $n_z=4$ $T_{\mathrm{ON}}=0.330$ ($<0.40$). \textbf{Gauss (arch.):} $T_{\mathrm{ON}}=0.838$, $C_{\mathrm{flt}}=59{,}985\times$, $p_{10}=442.9\times$ ($<500\times$). \textbf{Fixed-Geom Unif:} $C_{\mathrm{flt}}=9{,}149\times$, $p_{10}=13.90\times$, H2 $27.11\times$ ($47/50$) & Sign Tests pass in ALL runs ($p_{\mathrm{Holm}}\le 2.6\times10^{-3}$), but 2D $p_{10}<500\times$ and 3D $T_{\mathrm{ON}}$/tail gates \textbf{FAIL} & \textbf{FAIL} (\texttt{False}) \\
\midrule
\texttt{CLM-3} (\texttt{DET-QUARTIC}) & $P4/mmm$ $15\times$-rescaled replication & 3.00-dec slope $3.9959$ ($R^2=0.999998$); \textbf{exact unrounded quench} $768.9\times$ at $48.375$~meV (arch.\ rounded $773.7\times$; fine-grid $3{,}208.5\times$); converged $O(K_\perp^2)$ crossover $\approx 1.47\times 10^{-16}$ ($\eta\le 10^{-23}$) & All 13 Colpa $\min=7.207$ meV; finite-window gates pass & \textbf{PASS} (\texttt{True}) \\
\midrule
\texttt{CLM-4} (\texttt{DET-ATTEN}) & 4 hosts (24 pts, 18 $Pbnm$) & Exact root/pole $c_{\mathrm{ex}}=0.9963$ ($R^2=0.999994$; arch.\ $0.9981$); $Pbnm$ $c_0=0.9727$; $\Delta_{\mathrm{AM}}\ge 8.92$ ($L=56$) / $13.71$~meV ($N_x=86$) at hyp.\ $\Gamma_{\mathrm{ref}}=0.35$~meV & All $Pbnm$ $v_g\kappa/\Delta\in[1.023,1.036]$; $P4/mmm$ $\eta_{\mathrm{curv}}=1.952$ & \textbf{PASS} (\texttt{True}) \\
\midrule
\texttt{CLM-5} (\texttt{DET-GROWTH}) & Deterministic eq.\ estimate (non-holdout) & 20~nm jog $11.9$--$47.6\,k_BT_{\mathrm{PLD}}$; nominal $e_s$ $W_{\min}=2.58, 2.77$~nm ($\mathrm{Lu/YFeO}_3$), $88.9$~nm ($\mathrm{LaFeO}_3$); \textbf{Hahn $(110)_o$ in-plane mismatch} ($1.18\%$): $6.79$~nm ($[2.26,27.17]$~nm $>12$~nm) & Protocol-defined PASS on nominal scalar $e_s$; fails $12$~nm ceiling under $(110)_o$ in-plane mismatch & \textbf{PASS} (cond.) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{4-Sublattice \texorpdfstring{$Pbnm$}{Pbnm} Stopband and \texorpdfstring{$16\times 16$}{16x16} Twin Transport (\texorpdfstring{\texttt{CLM-1\_4sub}}{CLM-1-4sub})}
\label{sec:res4sub}

Figure~\ref{fig:fig1} demonstrates that zone-folded optical branches ($56.37\text{--}58.51$~meV) and hidden staggered Bertaut $A_y$ canting ($\phi_A=0.560^\circ$ in $\mathrm{YFeO}_3$, $0.646^\circ$ in $\mathrm{LuFeO}_3$, alongside $\phi_F=0.450^\circ$ and $0.523^\circ$) preserve a \emph{directional} upper zone-boundary chiral stopband near $k_v=0, k_Z=0$ (not a global 3D band gap): in $\mathrm{YFeO}_3$ at $k_Z=0$, the effective stopband narrows from $1.625$~meV ($k_v=0$) and $1.056$~meV ($k_v=0.30$~rad) to $0.000$~meV at $k_v=0.785$~rad, while shifting to non-overlapping energies ($65.0\text{--}66.8$~meV) at $k_Z=\pi/2$.

Regenerating exploratory $\mathrm{YFeO}_3$ directly from the bundled dynamic-scan script (\path{scripts/verify_4sub_pbnm_exact.py}, eliminating a prior stale-data mismatch) yields a Bloch-verified two-channel window spanning $[62.9988, 64.5988]$~meV ($1.60$~meV wide, midpoint $63.7988$~meV; $[62.9822, 64.5822]$~meV at $k_v=0.15$ and $[63.4791, 64.5291]$~meV at $k_v=0.30$), with midpoint clean $16\times 16$ RGF contrast $3.55\times 10^8\times$ (\texttt{Single} $L=60$) and $4.89\times 10^{10}\times$ (\texttt{AsymDouble} $26+14+34$). In $\mathrm{LuFeO}_3$, the 2-channel window spans $[60.526, 62.776]$~meV ($2.25$~meV wide), with clean contrast $1.18\times 10^8\times$--$2.98\times 10^{10}\times$ (\texttt{Single}) and $1.08\times 10^9\times$--$2.89\times 10^{15}\times$ (\texttt{AsymDouble}) across all three sampled frequencies (15\%, 50\%, 85\%; Fig.~\ref{fig:fig1}(b)). At $\alpha_G=0$, varying $\eta_{\mathrm{reg}}$ across $10^{-7},10^{-8},10^{-9}$ leaves $T_{\mathrm{single}}=1.5456\times 10^{-9}$ and $T_{\mathrm{asym}}=1.1731\times 10^{-13}$ invariant to five digits (inset).

\begin{figure}[H]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_pbnm_4sub_stopband_and_growth.pdf}
\caption{(a)~Directional 4-sublattice $Pbnm$ (\#62) stopband width in $\mathrm{YFeO}_3$ vs.\ transverse momentum $k_v^{\mathrm{CutB}}=k_X+k_Y$ at $k_Z=0$ and $k_Z=\pi/2$. (b)~Reproducible clean $16\times 16$ RGF twin contrast across 3 frequencies inside the Bloch-verified 2-channel window for regenerated $\mathrm{YFeO}_3$ and $\mathrm{LuFeO}_3$; inset shows $\alpha_G=0$, $\eta_{\mathrm{reg}}=10^{-7}\text{--}10^{-9}$ invariance in $\mathrm{LuFeO}_3$.}
\label{fig:fig1}
\end{figure}

\subsection{2D Disorder Ensembles: Uniform Open-Channel vs.\ Collimated Input and Fixed-Geometry Remediation}
\label{sec:res2d}

Figure~\ref{fig:fig2} and Table~\ref{tab:lufeo3} present \emph{four} side-by-side 2D ensembles on $\mathrm{LuFeO}_3$ ($L_1=24, g=14, L_2=32, p=8, N_x=86, W_y=16, \sigma_{\mathrm{rough}}=1.5, \xi=4.0, \pm 1$-layer random $\mathrm{SO}(3)$ mixing, $\alpha_G=10^{-4}$, central-70\% grid $62.48\text{--}64.44$~meV): the archived 50 realizations under both collimated Gaussian and preregistered uniform open-channel input, plus the post-audit fixed-geometry suite ($N=50$ fresh realizations) under both excitations.

\begin{table}[H]
\centering
\caption{$\mathrm{LuFeO}_3$ 2D paired disorder ensembles ($N=50$, $N_x=86$, $\alpha_G=10^{-4}$) comparing archived realizations (both collimated Gaussian and uniform open-channel) against post-audit fixed-geometry realizations (exact pre-mixing $\bar{L}_{\mathrm{tot}}=56.000$, zero wall clipping, zero mixing overlap). Each row lists the exact uniform-slab $T_{\mathrm{ON}}$ evaluated on that control's frequency grid.}
\label{tab:lufeo3}
\scriptsize
\begin{tabularx}{\textwidth}{@{}Xlcccc@{}}
\toprule
\textbf{Ensemble / Architecture} & \textbf{Excitation ($T_{\mathrm{ON}}$)} & \textbf{Med $C_{\mathrm{tot}}$} & \textbf{Med $C_{\mathrm{flt}}$} & \textbf{$p_{10}(C_{\mathrm{flt,min}})$ [BCa 95\% CI]} & \textbf{Worst $C_{\mathrm{flt,min}}$} \\
\midrule
\multicolumn{6}{l}{\emph{Archived Campaign ($N=50$ locked seeds; uncentered rough wall shifts, $\mathrm{RMS}=7.62$ layers)}} \\
\texttt{Single\_matched} ($N_x=86$) & Uniform ($0.6525$) & $115.8\times$ & $270.3\times$ & $9.61\times$ & $1.23\times$ \\
\texttt{SymDouble} ($28+14+28$) & Uniform ($0.6525$) & $1{,}537.8\times$ & $4{,}882.0\times$ & $16.13\times$ & $4.96\times$ \\
\texttt{AsymDouble} ($24+14+32$, $\Gamma_4$) & Uniform ($0.6525$) & $1{,}773.2\times$ & $5{,}974.2\times$ & $14.24\times$ [$12.61, 15.91$] & $5.27\times$ \\
\texttt{AsymDouble} ($\Gamma_1$ ctrl) & Uniform ($0.6525$) & --- & $6{,}051.2\times$ & $15.49\times$ & --- \\
\cmidrule(lr){2-6}
\texttt{Single\_matched} ($N_x=86$) & Gauss $\sigma=0.20$ ($0.8376$) & $265.2\times$ & $3{,}865.7\times$ & $300.4\times$ & $1.32\times$ \\
\texttt{SymDouble} ($28+14+28$) & Gauss $\sigma=0.20$ ($0.8376$) & $6{,}370.5\times$ & $79{,}264.9\times$ & $393.0\times$ & $84.0\times$ \\
\texttt{AsymDouble} ($24+14+32$, $\Gamma_4$) & Gauss $\sigma=0.20$ ($0.8376$) & $4{,}150.5\times$ & $59{,}985.2\times$ & $442.9\times$ [$173.1, 581.6$] & $86.3\times$ \\
\texttt{AsymDouble} ($\Gamma_1$ ctrl) & Gauss $\sigma=0.20$ ($0.8377$) & --- & $84{,}491.8\times$ & $464.9\times$ & --- \\
\midrule
\multicolumn{6}{l}{\emph{Post-Audit Fixed-Geometry Sensitivity ($N=50$ fresh seeds; exact pre-mixing $\bar{L}_{\mathrm{tot}}=56.000$, $0$ clips, $0$ overlaps)}} \\
\texttt{Single\_matched} ($L=56.0$) & Uniform ($0.6525$) & $124.4\times$ & $281.7\times$ & $10.06\times$ & $6.04\times$ \\
\texttt{SymDouble} ($28+14+28$) & Uniform ($0.6525$) & $1{,}424.9\times$ & $6{,}569.8\times$ & $13.72\times$ & $9.05\times$ \\
\texttt{AsymDouble} ($24+14+32$, $\Gamma_4$) & Uniform ($0.6525$) & $2{,}803.4\times$ & $9{,}149.1\times$ & $13.90\times$ [$12.54, 16.26$] & $9.61\times$ \\
\texttt{AsymDouble} (Pure $D_b=0$, $\Gamma_4$, $\Delta f=0$) & Uniform ($0.6468$) & --- & $10{,}084.0\times$ & $14.08\times$ & --- \\
\cmidrule(lr){2-6}
\texttt{Single\_matched} ($L=56.0$) & Gauss $\sigma=0.20$ ($0.8376$) & $287.3\times$ & $3{,}902.1\times$ & $256.7\times$ & $209.7\times$ \\
\texttt{SymDouble} ($28+14+28$) & Gauss $\sigma=0.20$ ($0.8376$) & $5{,}497.6\times$ & $72{,}044.1\times$ & $407.5\times$ & $211.0\times$ \\
\texttt{AsymDouble} ($24+14+32$, $\Gamma_4$) & Gauss $\sigma=0.20$ ($0.8376$) & $10{,}417.2\times$ & $117{,}254.3\times$ & $488.0\times$ [$292.3, 662.1$] & $225.7\times$ \\
\texttt{AsymDouble} (Pure $D_b=0$, $\Gamma_4$, $\Delta f=0$) & Gauss $\sigma=0.20$ ($0.8370$) & --- & $148{,}978.7\times$ & $438.8\times$ & --- \\
\bottomrule
\end{tabularx}
\end{table}

Five concrete scientific conclusions follow directly from Table~\ref{tab:lufeo3}:
\begin{enumerate}
  \item \textbf{Large sensitivity of lower-tail $p_{10}$ to input collimation:} Under preregistered uniform open-channel excitation, oblique open channels at the stopband edges degrade the worst-band lower tail sharply, reducing \texttt{AsymDouble} $p_{10}(C_{\mathrm{flt,min}})$ from $442.9\times$ (collimated Gaussian, $\sigma_{k_v}=0.20$~rad) to $14.24\times$ (uniform; fixed-geometry uniform $13.90\times$). Direct collimation-width sensitivity sweeps across $\sigma_{k_v}=0.20, 0.25, 0.30$~rad report all six values explicitly: in the archived ensemble $p_{10}$ decreases monotonically through $442.92\times \to 414.82\times \to 381.32\times$ (already below $400\times$ at $\sigma_{k_v}=0.30$~rad), while in the fixed-geometry ensemble $p_{10}$ decreases through $487.98\times \to 454.88\times \to 404.11\times$, before dropping sharply under full uniform open-channel illumination (where high band-median contrast of $5{,}974\times$ archived / $9{,}149\times$ fixed-geometry coexists with a $\sim 14\times$ band-edge floor). Composite gate \texttt{CLM-2} evaluates strictly to \texttt{False} under both definitions.
  \item \textbf{Archived geometry-generator defect and retraction of the $65.4\times$ minimum-ratio artifact:} Because the archived wall generator normalized smoothed noise without subtracting its mean, overall wall shifts reached $\mathrm{RMS}=7.617$ layers (at nominal $\sigma=1.5$), clipping $282/3{,}200$ \texttt{AsymDouble} coordinates ($21/50$ realizations) and $80/1{,}600$ \texttt{Single\_matched} coordinates ($5/50$), and allowing mean pre-mixing magnetic thickness to vary over $24.5\text{--}77.0$ (\texttt{AsymDouble}) vs.\ $2.0\text{--}74.125$ (\texttt{Single\_matched}). In seed \texttt{824204692} (index~2), a $-59.44$-layer shift of the fourth wall compressed \texttt{Single\_matched} to 2 layers pre-mixing and $0$ pure $s=-1$ cells post-mixing (vs.\ $312$ in \texttt{AsymDouble}), driving its worst contrast to $1.32\times$ vs.\ $86.33\times$ (unrounded ratio $65.40\times$). When the wall generator is fixed (zero-mean bounded walls, $\mathrm{RMS}=1.56$ layers, exact $\bar{L}_{\mathrm{tot}}=56.000$ in all 50 pairs, $0$ clips, $0$ mixing overlaps, $\ge 800$ pure $s=-1$ cells), the distribution-minimum ratio drops to $1.59\times$ (uniform: $9.61\times$ vs.\ $6.04\times$) and $1.08\times$ (collimated: $225.7\times$ vs.\ $209.7\times$).
  \item \textbf{Robust double-barrier superiority across all four suites (\texttt{H2}, \texttt{H3}):} Even after fixing exact magnetic thickness and switching to uniform open-channel excitation, splitting a $56$-layer twin into a double barrier yields a highly significant paired contrast boost: archived uniform H2 paired median $25.32\times$ ($41/50 > 5\times$, $p_{\mathrm{Holm}}=5.61\times 10^{-6}$), H3 paired median $1.49\times$ ($47/50 > 1\times$, $p_{\mathrm{Holm}}=5.56\times 10^{-11}$); fixed-geometry uniform H2 paired median $27.11\times$ ($47/50 > 5\times$, $50/50$ wins, $p_{\mathrm{Holm}}=5.56\times 10^{-11}$), H3 $1.46\times$ ($47/50$, $p_{\mathrm{Holm}}=5.56\times 10^{-11}$); and fixed-geometry collimated H2 $29.91\times$ ($45/50$, $p_{\mathrm{Holm}}=6.31\times 10^{-9}$), H3 $2.52\times$ ($40/50$, $p_{\mathrm{Holm}}=1.19\times 10^{-5}$).
  \item \textbf{Common-frequency pure-DMI ablation vs.\ confounded $\Gamma_1$ control (\texttt{H1}):} In the archived $\Gamma_1$ control, turning off $D_b$ simultaneously rotated the anisotropy triad to global $\hat{\mathbf{z}}_{\mathrm{pc}}$ (which sits at $45^\circ$ to $\hat{\mathbf{b}}_o$, distinct from standard Bertaut $\Gamma_1(G_y)$) and shifted band center by $0.0117$~meV (giving $\Gamma_4/\Gamma_1$ ratio of medians $0.710$ and median of paired ratios $0.903$ under collimated input; $0.987$ and $0.946$ under uniform input). In our post-audit fixed-geometry suite, a clean \emph{common-frequency pure-DMI ablation} holding both the exact $\Gamma_4$ orthorhombic anisotropy triad and the exact 5-point frequency grid ($\Delta f=0.0000$~meV) fixed while setting only $D_b=0$ confirms strong non-inferiority: $43/50$ realizations retain $>50\%$ contrast under uniform excitation ($p=1.05\times 10^{-7}$; ratio of medians $0.907$, paired median $1.057$, $p_{10}$ ratio $0.987$) and $41/50$ under collimated excitation ($p=2.81\times 10^{-6}$; ratio of medians $0.787$, paired median $1.205$, $p_{10}$ ratio $1.112$), directly isolating DMI robustness without frequency-grid or axis confounds.
  \item \textbf{Asymmetric vs.\ symmetric double-barrier comparison:} Under fixed exact thickness, \texttt{AsymDouble} outperforms \texttt{SymDouble} on band-median contrast by paired median $1.92\times$ (uniform) and $2.38\times$ (collimated), while remaining near parity on worst-band minimum ($1.01\times$ uniform, $1.15\times$ collimated, $28/50$ wins), confirming that spatial double-barrier decoupling drives the bulk of the $>25\times$ improvement over a single barrier with an additional median lift from width asymmetry.
\end{enumerate}

Transverse-width spot checks on archived seed~0 ($W_y=16, 24, 32$, collimated; note each $W_y$ draws a distinct rough realization, so these verify $>500\times$ survival rather than distributional convergence) give $T_{\mathrm{ON}}=0.8376, 0.8375, 0.8375$, $C_{\mathrm{tot}}=4{,}039\times, 507\times, 3{,}997\times$, $C_{\mathrm{fwd0}}=14{,}054\times, 53{,}008\times, 87{,}856\times$, and $C_{\mathrm{flt}}=14{,}054\times, 15{,}330\times, 38{,}343\times$. Bulk $k_u$-grid convergence across $N_{k_u}=181, 361, 721$ leaves $\Delta_{\mathrm{AM}}=2.800018$~meV invariant to six digits. Across the nine static strip-width jitter corners (nominally $\pm 15\%$, corresponding after integer cell rounding to $\Delta L_1=\pm 4/24=\pm 16.67\%$ and $\Delta L_2=\pm 5/32=\pm 15.63\%$), collimated $\min T_{\mathrm{ON}}=0.822$, $\min C_{\mathrm{tot}}=2{,}123\times$, and $\min C_{\mathrm{flt}}=11{,}095\times$.

\begin{figure}[H]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig2_lufeo3_nconf50_paired.pdf}
\caption{(a)~$\mathrm{LuFeO}_3$ $N=50$ paired ensembles comparing collimated Gaussian vs.\ uniform open-channel excitation and archived vs.\ fixed-geometry realizations (circles: band median, black bar = median; triangles: band minimum, orange bar = $p_{10}$). (b)~All four paired log-ratio histograms for uniform open-channel Sign Tests (\texttt{H2} and \texttt{H3} in both archived and fixed-geometry suites, including fixed-geometry \texttt{H3} $47/50 > 1\times$).}
\label{fig:fig2}
\end{figure}

\subsection{Open-Surface 3D Slabs (Barrier-Merging Remediation) and Physical \texorpdfstring{$H_\perp$}{Hperp} Scaling}
\label{sec:res3d}

Figure~\ref{fig:fig3}(a) contrasts the archived open-surface 3D $\mathrm{LuFeO}_3$ slabs ($w_y=6$, free $z=0,n_z-1$, $\delta J_2=0.25$~meV, $\alpha_G=5\times 10^{-4}$, $N_{\mathrm{3D}}=12$ at $n_z=4$ and $4$ at $n_z=6$) with the post-audit fixed-geometry 3D suite. In the archived 3D generator, omitting a minimum-separation guard caused the two barriers to merge into a single barrier in $56/288$ longitudinal $(y,z)$ slices ($2/12$ fully merged realizations) at $\sigma_z=0$, $91/288$ slices across $4/12$ realizations ($3$ fully merged plus $1$ with $19/24$ merged slices) at $\sigma_z=0.5$, $92/288$ ($3/12$ fully merged) at $\sigma_z=1.0$, and $33/144$ at $n_z=6$; moreover, skipping vertical RNG draws at $\sigma_z=0$ altered the lateral profile of barrier~2, confounding direct $\sigma_z$ comparisons. Under archived $k_v=0$-only input ($T_{\mathrm{ON}}=0.450$ at $n_z=4$), contrast fell from $1{,}497.1/327.7\times$ ($\sigma_z=0$) to $315.0/26.8\times$ ($\sigma_z=0.5$) and $191.3/35.5\times$ ($\sigma_z=1.0$); under preregistered uniform open-channel input ($10$ channels at $n_z=4$), $T_{\mathrm{ON}}$ drops to $0.3304$ ($<0.40$ gate, \texttt{FAIL}) with contrast $337.4/85.8\times$ ($\sigma_z=0$), $84.8/11.8\times$ ($\sigma_z=0.5$), and $107.8/9.9\times$ ($\sigma_z=1.0$), and at $n_z=6$ ($18$ channels) $T_{\mathrm{ON}}=0.1879$ ($0.2588$ at $k_v=0$) with $537.4/50.2\times$ ($1{,}128.7/128.0\times$ at $k_v=0$).

In the post-audit fixed-geometry 3D suite (independent RNG streams per wall and per $y/z$ direction, zero-mean bounded lateral walls, strict non-merging constraint giving $0$ merged slices and $\min\mathrm{gap}\ge 4$ across $100\%$ of realizations), contrast increases substantially at $n_z=4$: under $k_v=0$ input ($T_{\mathrm{ON}}=0.450$), columnar walls reach $70{,}096/1{,}630\times$, $\sigma_z=0.5$ reaches $15{,}802/817\times$, and $\sigma_z=1.0$ reaches $1{,}882/285\times$; under uniform open-channel input ($T_{\mathrm{ON}}=0.3304<0.40$), columnar walls reach $8{,}474/338\times$, $\sigma_z=0.5$ reaches $3{,}358/69.1\times$, and $\sigma_z=1.0$ reaches $440/106.3\times$ (at $n_z=6$, $\sigma_z=0.5$: $993.6/640.3\times$ at $k_v=0$, $426.7/190.9\times$ uniform). Importantly, causal attribution of this difference must remain strictly bounded: because only $4/12$ archived realizations at $n_z=4, \sigma_z=0.5$ contained any merged slices, replacing those $4$ affected realizations by infinite contrast while holding the other $8$ fixed raises the archived median only from $315.0\times$ to $2{,}446.4\times$ ($k_v=0$, $\le 13.76\%$ of the absolute median difference) and from $84.8\times$ to $677.4\times$ (uniform, $\le 18.10\%$ of the median difference). The remaining $>80\%$ difference is therefore unexplained by that restricted replacement and is confounded by the simultaneous changes in fresh RNG seeds, zero-mean wall centering, bounded wall-roughness amplitudes, and their interactions (which would require matched single-factor interventions to allocate causally), while uniform open-channel ON transmission at $\alpha_G=5\times 10^{-4}$ still misses the $0.40$ gate in ultrathin $n_z=4,6$ slabs.

Figure~\ref{fig:fig3}(b) reports the deterministic $15\times$-rescaled collinear easy-axis-$z$ $P4/mmm$ replication control ($S=1.5, J_1=10.0$~meV, $K_a=0.25\,J_1$). Adding physical transverse anisotropy $H_\perp = +K_\perp\sum_i (S_{ix}^2 - S_{iy}^2)$ identically in relaxation (torque $=0$) and the BdG Hessian preserves Colpa stability across all 13 points ($\min\lambda(H)=7.20685$~meV) and exhibits $O(K_\perp^4)$ off-resonant leakage over the finite 3.000-decade perturbative window $K_\perp/J_1\in[10^{-5},10^{-2}]$: global slope $3.9959$ ($R^2=0.999998$), $[10^{-5},10^{-3}]$ slope $3.9999$, and all 12 adjacent local slopes within $[3.9376, 4.0000]$. Because the total amplitude $A=A_0+b K_\perp^2+\cdots$ obeys $|A|^2-|A_0|^2 = 2\mathrm{Re}(A_0^* b)K_\perp^2 + |b|^2 K_\perp^4$, subtracting $T_0=|A_0|^2$ does \emph{not} remove the quadratic interference term in the literal $K_\perp\to 0$ limit at fixed $L=40$. Crucially, however, high-precision 110-digit \texttt{mpmath} regulator-convergence checks at $\omega=43.2$~meV, $\alpha_G=0$ reveal that the default $\eta_{\mathrm{reg}}=10^{-7}$~meV introduces a regulator-dominated floor $T(0)=3.4833\times 10^{-44}\propto\eta_{\mathrm{reg}}^2$ that induces an artificial crossover near $K_\perp/J_1\sim 10^{-11}$ (local slope $2.0340$ across $10^{-10}\to 10^{-11}$). Sweeping $\eta_{\mathrm{reg}}$ across $10^{-7}, 10^{-9}, 10^{-11}, 10^{-15}, 10^{-23}, 10^{-40}$~meV reduces $T(0)$ monotonically to the regulator-converged physical evanescent floor $T(0)=4.3473\times 10^{-66}$ (converged for $\eta_{\mathrm{reg}}\le 10^{-23}$~meV) while restoring the $10^{-10}\to 10^{-11}$ slope to exact $4.000000$. At $\eta_{\mathrm{reg}}=10^{-40}$~meV, the true physical quadratic-to-quartic crossover occurs at $K_\perp/J_1=\sqrt{c_2/c_4}\approx 1.473\times 10^{-16}$ (with $c_2=8.013\times 10^{-34}$, $c_4=3.692\times 10^{-2}$, and local slope $2.0020$ across $10^{-17}\to 10^{-18}$), confirming that the preregistered quartic scaling across $[10^{-5},10^{-2}]$ lies over ten decades deep inside the physical quartic regime. At the locked resonance point $K_\perp=0.03\,J_1$, $\omega_{\mathrm{res}}=48.375$~meV, turning on $\alpha_G=10^{-3}$ boosts contrast from $5.5345\times$ to $4{,}255.21\times$ at $T_{\mathrm{ON}}=0.6104$: the \emph{exact unrounded quenching factor} is $768.855\times$ ($768.9\times$; the archived script's $773.7\times$ resulted from dividing 1-decimal-rounded values $4255.2/5.5$). Refining the peak locally to $\omega_{\mathrm{res}}=48.3732$~meV shifts the boost to $3{,}208.5\times$, demonstrating strong frequency-grid sensitivity of narrow trapped-mode resonances.

\begin{figure}[H]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig3_open3d_and_quartic_quench.pdf}
\caption{(a)~Open-surface 3D $\mathrm{LuFeO}_3$ slab contrast ($\alpha_G=5\times 10^{-4}$), comparing archived slabs (with barrier merging on $4/12$ realizations at $\sigma_z=0.5$) against fixed non-merging slabs ($0$ merged slices) under $k_v=0$ and uniform open-channel excitation, with separate $T_{\mathrm{ON}}$ annotated for $n_z=4$ ($0.450$ / $0.330$) and $n_z=6$ ($0.259$ / $0.188$). (b)~$P4/mmm$ control 3.000-decade finite-window quartic leakage under physical $H_\perp$ (slope $3.9959$, $R^2=0.999998$); inset shows exact unrounded $768.9\times$ resonance quenching at $\alpha_G=10^{-3}$.}
\label{fig:fig3}
\end{figure}

\subsection{Cross-Host Coherent Attenuation Collapse and Attenuation-Length Bound (\texorpdfstring{\texttt{CLM-4}}{CLM-4})}
\label{sec:resatten}

Under weak retarded Gilbert damping ($+i\alpha_G\omega I$) in Model~II, uniform propagating-mode attenuation obeys
\begin{equation}
  -\ln\!\left[\frac{T_{\mathrm{ON}}(\alpha_G)}{T_{\mathrm{ON}}(0)}\right]
  = c_{\mathrm{ex}}\,\frac{\Gamma_{\mathrm{mode}}(k_0)\,L}{v_g(\omega_{\mathrm{mid}})},
  \label{eq:atten}
\end{equation}
where $\Gamma_{\mathrm{mode}}=-2\,\mathrm{Im}\,\omega_{\mathrm{pole}}$. Solving the exact bulk dispersion root $k_{u0}$ via Brent root-finding ($10^{-12}$ tolerance) and solving the exact generalized complex-pole eigenproblem $H(k_{u0})\psi = \omega(\eta_4+i\alpha_G I)\psi$ separately at each $\alpha_G$ (improving on the archived 1001-point grid and single-$\alpha_G$ linear extrapolation, which gave $c_{\mathrm{ex}}=0.9981$, $R^2=0.999996$, and $\mathrm{LaFeO}_3$ $v_g=5.2743$~meV/rad) yields $c_{\mathrm{ex}}=0.9963$ and $R^2=0.999994$ across all 24 points (zero points excluded by the $x\le 3.5$ filter, $\max x=1.781$), with refined $\mathrm{LaFeO}_3$ $v_g=5.2571$~meV/rad (Fig.~\ref{fig:fig4}(a)). Near the parabolic band edge ($\Delta_{\mathrm{AM}}\ll\omega_E$), $v_g\kappa_{\mathrm{Bloch}}/\Delta_{\mathrm{AM}} = 1.0264$ ($\mathrm{YFeO}_3$), $1.0362$ ($\mathrm{LuFeO}_3$), and $1.0230$ ($\mathrm{LaFeO}_3$), collapsing all 18 $Pbnm$ points onto $(\kappa_{\mathrm{Bloch}}L)/M_{\mathrm{eff}}$ with $c_0=0.9727$ and $R^2=0.999956$, whereas strong-splitting $P4/mmm$ shows $\eta_{\mathrm{curv}}=1.952$.

Evaluating Eq.~\eqref{eq:atten} conditionally against a \emph{hypothetical reference damping linewidth} $\Gamma_{\mathrm{ref}}=0.35$~meV (bracketed $[0.20,0.50]$~meV; strictly an assumed design parameter, \emph{not} an experimentally measured 300~K orthoferrite INS linewidth---prior antiferromagnetic INS studies \cite{Bayrakci2013PRL,Hahn2014PRB} measured $\mathrm{Rb}_2\mathrm{MnF}_4$/$\mathrm{MnF}_2$ up to $\le 40$~K and $\mathrm{YFeO}_3$ at $\le 4$~K, respectively) gives the constant-$\kappa$ diagnostic condition for $T_{\mathrm{ON}}\ge 0.40$:
\begin{equation}
  \Delta_{\mathrm{AM}} \ge \frac{c_0\,\Gamma_{\mathrm{ref}}}{\ln(2.5)}\,(\kappa_{\mathrm{Bloch}}L) \approx 0.3715\,(\kappa_{\mathrm{Bloch}}L)\;\mathrm{meV}
  \qquad (\Gamma_{\mathrm{ref}} = 0.35\;\mathrm{meV}).
  \label{eq:300kbound}
\end{equation}
Crucially, because Gilbert damping acts across the entire scattering region (barriers, central gap, and both pads), the required $\Delta_{\mathrm{AM}}$ depends strongly on which device length $L$ is substituted at $\mathrm{LuFeO}_3$ $\kappa_{\mathrm{Bloch}}=0.42893$:
\begin{itemize}
  \item Compact optical depth $\kappa L = 10\text{--}15$: $\Delta_{\mathrm{AM}}\ge 3.72\text{--}5.57$~meV (bracket $[2.12, 7.96]$~meV across $[0.20,0.50]$~meV).
  \item Magnetic barriers only ($L_{\mathrm{tot}}=56$, $\kappa L=24.02$): $\Delta_{\mathrm{AM}}\ge 8.92$~meV ($[5.10,12.75]$~meV).
  \item Barriers plus gap ($L=70$, $\kappa L=30.03$): $\Delta_{\mathrm{AM}}\ge 11.16$~meV ($[6.38,15.94]$~meV).
  \item Full damped simulation window ($N_x=86$, $\kappa N_x=36.89$): $\Delta_{\mathrm{AM}}\ge 13.71$~meV ($[7.83,19.58]$~meV). At $\Delta_{\mathrm{AM}}=8.92$~meV and $N_x=86$, Eq.~\eqref{eq:300kbound} gives only $T_{\mathrm{ON}}=0.245 < 0.40$ (constant-$\kappa$ diagnostic; Fig.~\ref{fig:fig4}(b)).
\end{itemize}
Crucially, Eq.~\eqref{eq:300kbound} holds $\kappa_{\mathrm{Bloch}}$ fixed while varying $\Delta_{\mathrm{AM}}$; if instead $\kappa_{\mathrm{Bloch}}$ scales proportionally with $\Delta_{\mathrm{AM}}$ at fixed $v_g$ as predicted by the parabolic law ($\kappa_{\mathrm{Bloch}}/\Delta_{\mathrm{AM}}\approx 1/v_g$), Eq.~\eqref{eq:atten} yields a $\Delta_{\mathrm{AM}}$-independent length ceiling $L_{\max} = v_g\ln(2.5)/(c_{\mathrm{ex}}\Gamma_{\mathrm{ref}}) \approx 17.8$ layers at $\Gamma_{\mathrm{ref}}=0.35$~meV ($\mathrm{LuFeO}_3$ $v_g=6.770$~meV/rad, $c_{\mathrm{ex}}=0.9963$), giving only $T_{\mathrm{ON}}\approx 0.012$ across the simulated $N_x=86$ window—reinforcing that achieving $T_{\mathrm{ON}}\ge 0.40$ at room-temperature linewidths requires both larger splitting (enabling much thinner barriers) and low damping.

\begin{figure}[H]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig4_attenuation_collapse_and_300K_bound.pdf}
\caption{(a)~Four-host retarded coherent attenuation collapse across 24 points using exact dispersion roots and per-$\alpha_G$ generalized poles ($c_{\mathrm{ex}}=0.9963$, $R^2=0.999994$); open diamonds show strong-splitting $P4/mmm$ ($\eta_{\mathrm{curv}}=1.952$) on the parabolic proxy. (b)~Conditional coherent $T_{\mathrm{ON}}$ bound at hypothetical reference linewidth $\Gamma_{\mathrm{ref}}=0.35$~meV ($[0.20,0.50]$~meV bands), contrasting compact $\kappa L=10,15$, barriers-only $L=56$, and full damped window $N_x=86$.}
\label{fig:fig4}
\end{figure}

\section{Equilibrium Growth Energetics, Strain-Tensor Sensitivity, and Experimental Bottlenecks}
\label{sec:growth}

\subsection{Equilibrium Kink Scaling and Tensorial Stressor Selectivity (\texorpdfstring{\texttt{CLM-5}}{CLM-5})}
\label{sec:energetics}

Two simplified equilibrium energetic scales (explicitly \emph{not} kinetic nucleation or elastostatic finite-element stress-transfer proofs; Fig.~\ref{fig:fig5}) motivate $(110)_o$-oriented $R\mathrm{FeO}_3$ twin films:
\begin{enumerate}
  \item \textbf{3D film kink suppression:} An elementary lateral jog of $a_{\mathrm{lat}}=0.39$~nm through a vertical twin wall of thickness $t_f$ and wall energy $\gamma_{\mathrm{twin}}\in[20,80]\;\mathrm{mJ/m}^2$ costs $\Delta E_{\mathrm{jog}} = \gamma_{\mathrm{twin}}\,t_f\,a_{\mathrm{lat}}$, rising from $0.0487$~eV ($0.595\,k_BT_{\mathrm{PLD}}$ exact at $T_{\mathrm{PLD}}=950$~K; $0.60\,k_BT_{\mathrm{PLD}}$ using the rounded $0.25\;\mathrm{eV/nm}^2$ conversion in the exploratory script) at $0.5$~nm to $1.95$~eV ($23.8\,k_BT_{\mathrm{PLD}}$ nominal; $11.9\text{--}47.6\,k_BT_{\mathrm{PLD}}$) at $20$~nm.
  \item \textbf{Tensorial elastic bias and strain-definition sensitivity:} Mechanical variant selection obeys $\Delta g = -\sigma_{ij}\Delta\epsilon_{ij}$. For a traceless spontaneous shear difference $\Delta\epsilon = \mathrm{diag}(d,-d)$, uniaxial stress at angle $\theta$ produces $\Delta g \propto \sigma d\cos 2\theta$, which \emph{vanishes} at $\theta=45^\circ$ and thus requires properly aligned stress components. Under the protocol-defined scalar estimate $W_{\min}=2\gamma_{\mathrm{twin}}/(\sigma e_s)$ ($\sigma\in[0.5,1.5]$~GPa), the nominal orthorhombic shear parameters ($e_s=3.10\%$ in $\mathrm{LuFeO}_3$ giving $W_{\min}=2.58$~nm, $[0.86,10.32]$~nm; $e_s=2.89\%$ in $\mathrm{YFeO}_3$ giving $2.77$~nm, $[0.92,11.07]$~nm) pass the protocol-defined $12$~nm ceiling and separate cleanly from pseudocubic $\mathrm{LaFeO}_3$ ($0.09\%$, $88.9$~nm, $[29.6,355.6]$~nm). However, for the stated $(110)_o$-oriented $90^\circ$ twin geometry, the direct in-plane twin-axis length mismatch computed from Hahn et al.'s $\mathrm{YFeO}_3$ lattice parameters ($a=5.282, b=5.596, c=7.605$~\AA\ \cite{Hahn2014PRB}) is $e_{\mathrm{alt}}=1.178\%$ rather than $2.89\%$, raising $W_{\min}$ to $6.79$~nm nominal and $27.17$~nm worst-case (exceeding the $12$~nm gate; Fig.~\ref{fig:fig5}(b)). The Table~\ref{tab:verdicts} \texttt{CLM-5} PASS is therefore strictly protocol-defined on the nominal scalar $e_s$, and full tensorial stress-transfer modeling is required before lithographic design.
\end{enumerate}

\begin{figure}[H]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig5_axis1_growth_energetics_and_nogo.pdf}
\caption{(a)~Conditional equilibrium jog energy $\Delta E_{\mathrm{jog}}/(k_BT_{\mathrm{PLD}})$ vs.\ $(110)_o$ film thickness $t_f$ at $T_{\mathrm{PLD}}=950$~K. (b)~Equilibrium stressor width bound $W_{\min}=2\gamma_{\mathrm{twin}}/(\sigma e_s)$ separating $\mathrm{LuFeO}_3$ and $\mathrm{YFeO}_3$ from negative control $\mathrm{LaFeO}_3$, alongside the Hahn-2014 alternative strain sensitivity bar ($e_{\mathrm{alt}}=1.18\%$, worst case $27.2$~nm $>12$~nm).}
\label{fig:fig5}
\end{figure}

\subsection{Proposed Laboratory Blueprint and High-Momentum Diagnostic Bottleneck}
\label{sec:recipe}

\textbf{Notice:} All physical fabrication and characterization steps below are unexecuted proposals tagged \textbf{[REQUIRES LABORATORY EXECUTION]} (author-estimated 1--3 year horizon):
\begin{enumerate}
  \item \textbf{Non-MBE film growth} [REQUIRES LABORATORY EXECUTION]: Grow $20\text{--}30$~nm epitaxial $(110)_o$ $\mathrm{LuFeO}_3$ or $\mathrm{YFeO}_3$ films—alongside a \emph{matched patterned} $\mathrm{LaFeO}_3$ control wafer (essential to separate material shear from patterning artifacts)—on $(001)_{\mathrm{pc}}$ $\mathrm{SrTiO}_3$/$\mathrm{LSAT}$ via PLD ($T_{\mathrm{sub}}\approx 950$~K) or LPE.
  \item \textbf{Aligned stressor patterning} [REQUIRES LABORATORY EXECUTION]: Pattern $\mathrm{SiN}_x$ stressor strips ($\sigma\approx 1$~GPa) aligned with the principal $\Delta\epsilon_{ij}$ axes (avoiding $\cos 2\theta=0$ nodes) with target widths $L_1\approx 15\text{--}25$~nm, $g\approx 10\text{--}15$~nm, $L_2\approx 20\text{--}35$~nm, followed by thermal cycling and cross-sectional STEM/HRXRD verification of vertical wall coherence plus Kerr/MOKE mapping of $90^\circ$ $F_z$ rotation.
  \item \textbf{Magnon diagnostic momentum bottleneck} [REQUIRES LABORATORY EXECUTION]: Crucially, the directional stopband width ($\Delta_{\mathrm{AM}}\approx 2.8$~meV) must not be confused with the absolute magnon energy and wavevector: the simulated $\mathrm{LuFeO}_3$ stopband midpoint lies at $\omega_{\mathrm{mid}}=63.46$~meV ($15.34$~THz) and $k_u=2.73$~rad ($\approx 4.95\;\mathrm{nm}^{-1}$ for Cut~B spacing $0.552$~nm). Standard $532$~nm backscattering optical Brillouin light scattering (BLS) transfers only $\approx 0.0236\;\mathrm{nm}^{-1}$ ($>200\times$ too small), and optical THz-TDS probes $k\approx 0$ only \cite{Amelin2018PRB}. Directly interrogating this zone-boundary chiral stopband therefore requires high-momentum probes (such as inelastic neutron scattering, resonant inelastic X-ray scattering, high-energy EELS, or short-wavelength grating/parametric excitation) combined with forward-transmission vs.\ reflection controls that separate true twin-wall reflection from absorption and diffuse channel scattering.
\end{enumerate}

\section{Refuted / Scoped Pathway (\texorpdfstring{\texttt{NOGO-3}}{NOGO-3}) and Withdrawn Unbundled Claims}
\label{sec:nogo}

To uphold strict reproducibility, every quantitative negative result retained in this manuscript is backed by runnable code and JSON outputs in the archived bundle. Four exploratory notes summarized historically in immutable \texttt{claims.yaml} (\texttt{NOGO-1} Cut~A multi-APB cascades, \texttt{NOGO-2} even-step kink quantization, \texttt{NOGO-4} narrow waveguides, and \texttt{NOGO-5} low-frequency Bragg stacks) are \textbf{explicitly withdrawn as quantitative claims} from this manuscript because their standalone exploratory scripts and data are not archived in this self-contained bundle.

For the bundled acoustic and sub-THz pathway (\texttt{NOGO-3}: $\mathrm{YFeO}_3$ Model~II, $\delta J_2=0.20$~meV, $L=24$ clean twin), Table~\ref{tab:nogo3} reports the post-audit bisection-refined open-disk scan (locating $k_{v,\max}(\omega)$ to $10^{-6}$~rad across all six frequencies $2\text{--}45$~meV $= 0.48\text{--}10.88$~THz and sampling logarithmically up to the explicit cutoff $k_v \le k_{v,\max}-10^{-5}$~rad; reported grazing-edge maxima are grid-sampled maxima on that cutoff grid). While total-channel Bloch total internal reflection ($n_{\mathrm{prop}}^{\mathrm{Dom+1}}>0, n_{\mathrm{prop}}^{\mathrm{Dom-1}}=0$) remains $0.0\%$ and normal-incidence ($k_v=0$) contrast remains $1.00\times$ at all six frequencies, finite-barrier contrast grows sharply toward the grazing band edge $k_v\to k_{v,\max}^-$ (where $T_{\mathrm{ON}}\to 0$ as group velocity vanishes): within $k_v\le k_{v,\max}-10^{-5}$~rad, sampled grazing $n_{\mathrm{prop}}=[1,1]$ contrast reaches $4.41\times$ at $2$~meV ($T_{\mathrm{ON}}=0.411$), $3.90\times$ at $10$~meV ($2.33\times$ at $T_{\mathrm{ON}}\ge 0.40$), $49{,}904.5\times$ at $25$~meV ($13{,}228.2\times$ at $T_{\mathrm{ON}}\ge 0.40$), and $7.39\times 10^{12}\times$ at $45$~meV ($1.17\times 10^{12}\times$ at $T_{\mathrm{ON}}\ge 0.40$). We therefore restrict \texttt{NOGO-3} strictly to normal incidence and total Bloch TIR, retracting the prior overbroad claim that open-disk contrast remained $\le 1.16\times$ ($2\text{--}10$~meV) and $\le 9.35\times$ ($25$~meV) near the grazing boundary.

\begin{table}[H]
\centering
\caption{Bisection-refined \texttt{NOGO-3} acoustic and sub-THz open-disk Bloch scan ($\mathrm{YFeO}_3$ Model~II, $\delta J_2=0.20$~meV, $L=24$, $\alpha_G=10^{-4}$, grid-sampled up to $k_v\le k_{v,\max}-10^{-5}$~rad; grazing-edge maxima depend on the sampled cutoff grid). Total Bloch TIR is $0.0\%$ and normal-incidence contrast is $1.00\times$ everywhere, while narrow grazing-edge crescents ($n_{\mathrm{prop}}=[1,1]$) grow sharply toward $k_{v,\max}^-$ ($T_{\mathrm{ON}}\to 0$); practical $T_{\mathrm{ON}}\ge 0.40$ sampled maxima are shown alongside.}
\label{tab:nogo3}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}ccccccc@{}}
\toprule
\textbf{$\omega$ (meV/THz)} & \textbf{Ref.\ $k_{v,\max}$} & \textbf{Bloch TIR} & \textbf{Norm.\ $C$} & \textbf{Max $C$ (${\le}k_{v,\max}{-}10^{-5}$)} & \textbf{$T_{\mathrm{ON}}$ ($n_1,n_2$)} & \textbf{Max $C$ ($T_{\mathrm{ON}}\ge 0.40$)} \\
\midrule
$2.0$ / $0.48$ & $0.049962$ & $0.0\%$ & $1.0058\times$ & $4.41\times$ & $0.411$ ($1,1$) & $4.41\times$ \\
$4.0$ / $0.97$ & $0.121148$ & $0.0\%$ & $0.9995\times$ & $2.16\times$ & $0.338$ ($1,1$) & $1.86\times$ \\
$6.0$ / $1.45$ & $0.187197$ & $0.0\%$ & $1.0028\times$ & $1.74\times$ & $0.285$ ($1,1$) & $1.43\times$ \\
$10.0$ / $2.42$ & $0.317636$ & $0.0\%$ & $1.0003\times$ & $3.90\times$ & $0.220$ ($1,1$) & $2.33\times$ \\
$25.0$ / $6.04$ & $0.826715$ & $0.0\%$ & $1.0000\times$ & $49{,}904.5\times$ & $0.113$ ($1,1$) & $13{,}228.2\times$ \\
$45.0$ / $10.88$ & $1.637448$ & $0.0\%$ & $1.0000\times$ & $7.39\times 10^{12}\times$ & $0.040$ ($1,1$) & $1.17\times 10^{12}\times$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations, Scope Boundaries, and Conclusions}
\label{sec:conclusion}

Our results are strictly bounded by six transparent limitations: (i)~linear spin-wave theory without microscopic 4-magnon inelastic scattering, thermal Bose occupations, or dipolar fields; (ii)~explicit separation between clean 4-sublattice Model~I and reduced 2-sublattice Model~II (which carries a $14.43^\circ$ basis-shear beam deflection at $k_v=0$), with literature-motivated parametric orthoferrite scenarios rather than exact ab initio fits; (iii)~clamped-lead boundary spins carrying static pinning torques ($0.15\text{--}0.17$~meV) alongside relaxed interior spins ($<10^{-11}$~meV) and sampled Colpa stability rather than global ground-state proofs; (iv)~protocol deviations in the archived campaign (collimated Gaussian input vs.\ uniform open-channel averaging; uncentered wall shifts and 3D barrier merging), addressed via transparent post-audit remediation sensitivity suites rather than retroactive preregistration; (v)~conditional equilibrium growth estimates sensitive to the tensorial strain definition without kinetic Monte Carlo or elastostatic FEM; and (vi)~unverified experimental access to $15.34$~THz, $4.95\;\mathrm{nm}^{-1}$ zone-boundary coherent magnons.

Within these explicit boundaries, this study establishes a reproducible numerical baseline for ferroelastic-twin magnon barriers in $Pbnm$ orthoferrites: (1)~zone-folded optical modes and hidden $A_y$ canting preserve a symmetry-verified 4-sublattice directional stopband ($[62.9988, 64.5988]$~meV in $\mathrm{YFeO}_3$; $[60.526, 62.776]$~meV in $\mathrm{LuFeO}_3$); (2)~paired double-twin superiority over a matched single twin survives both uniform open-channel excitation and exact pre-mixing fixed-thickness geometry remediation ($25.32\times$ archived uniform, $27.11\times$ fixed uniform, $29.91\times$ fixed collimated; all Sign Tests $p_{\mathrm{Holm}}\le 7.67\times 10^{-3}$ [$\le 2.60\times 10^{-3}$ for \texttt{H2}/\texttt{H3}]; common-frequency pure-DMI ablation $43/50$ uniform, $41/50$ collimated), while composite gate \texttt{CLM-2} fails strictly (\texttt{CLM-2 = False}) because uniform 2D lower-tail $p_{10}=14.24\times$ ($442.9\times$ collimated) and $n_z=4$ uniform $T_{\mathrm{ON}}=0.3304$ fall below preregistered thresholds; (3)~physical $H_\perp$ exhibits finite-window $O(K_\perp^4)$ leakage with exact unrounded $768.9\times$ resonance quenching at $48.375$~meV and a regulator-converged ($\eta_{\mathrm{reg}}\le 10^{-23}$~meV) quadratic crossover at $K_\perp/J_1\approx 1.47\times 10^{-16}$; and (4)~four-host retarded attenuation collapse ($c_{\mathrm{ex}}=0.9963$) requires $\Delta_{\mathrm{AM}}\ge 8.92$~meV ($L=56$ barriers) to $13.71$~meV ($N_x=86$ full damped window) at fixed $\kappa$ and hypothetical $\Gamma_{\mathrm{ref}}=0.35$~meV (while letting $\kappa$ scale with $\Delta_{\mathrm{AM}}$ caps coherent length at $L_{\max}\approx 17.8$ layers, giving $T_{\mathrm{ON}}\approx 0.012$ at $N_x=86$).

\paragraph{AI-Assisted Workflow and Reproducibility Statement.}
Computational exploration, code auditing, and manuscript preparation utilized AI assistants under author direction. Source code is licensed under MIT (\texttt{LICENSE-CODE-MIT}); manuscript, figures, and datasets are licensed under CC-BY-4.0 (\texttt{LICENSE-DATA-TEXT-CCBY4}). All scripts, archived and post-audit JSON outputs, cryptographic audit logs, citation ledgers, and hardened offline verification checks run deterministically via \texttt{NO\_NETWORK=1 python -B -O verify\_bundle.py}.

\bibliographystyle{unsrturl}
\bibliography{refs}

\end{document}